\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The least undecidable degree for plane equations over a ring of functions},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries The least undecidable degree for plane equations\\over a ring of functions}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a fixed finitely generated subring of
\(\Q(S)\) with constants \(\Z\) in which solvability of
plane equations with integer coefficients is decidable
through degree two and undecidable in degree three.
The inverse parameter of a cuspidal cubic recovers a
product of fixed polynomials to integer powers.
Two congruences remove the constant factor and determine
the input exponent. The quadratic term at the cusp then
recovers every multiplication in an integer system.
For conics the same ring condition forces units to be
constant after any quadratic extension of scalars.
Over a different regular ring obtained by deleting
infinitely many rational points, a split conic suffices
for undecidability.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Let \(A\subset\Q(S)\) have \(A\cap\Q=\Z\). How small
can the degree of a plane equation with integer
coefficients be if the question of an \(A\)-point is
undecidable? For \(A=\Z[S]\) evaluation at zero gives
an integer point from every \(A\)-point. We construct
a finitely generated \(A\) for which this implication
holds through degree two, while one family of cubics
without integer points recognises a computably enumerable
complete set. The degree threshold concerns this one ring.

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} gave the Diophantine representation
of computably enumerable sets. Denef~\cite{DenefPoly}
used Pell equations in the study of polynomial rings.
Koymans and Pagano~\cite{KP22} proved undecidability
for infinite rings finitely generated over the integers.
The number of variables and the degree in that theorem
are unrestricted. Miller~\cite{RM19} studied the
computability of the Diophantine problem as the set of
inverted rational primes varies. In our example with
infinitely many denominators the inverted polynomials
are linear and the set of their rational roots is recursive.

For ordinary integers Sun and Xie~\cite[Theorem~1.1]{SX}
give a representation with five unrestricted integers
and another with three unrestricted integers and one
nonnegative integer. The passage from five variables
over \(\Z\) to two over a ring containing functions
changes the domain. In fact the cubic family below
has eventually periodic solvability over every subring
of a number field. Our proofs use the classical
representation theorem independently of the preprint.

\begin{definition}\label{def:cusp63}
For \(e\in\mathbb N=\{0,1,\ldots\}\) put
\[
 q=219=3\cdot73,\quad D=2\cdot3^{12(e+1)},\qquad
 X=31+qx,\quad Y=166+qy .
\]
Use the polynomial
\begin{equation}\label{eq:cusp63}
           P_e(x,y)=Y^2-X^2Y-DX^3 .
\end{equation}
Only one coefficient in the \(X,Y\) coordinates changes.
The dependence on the index \(e\) is exponential.
\end{definition}

\begin{restated}{th:cusp63}
Fix a list of integral polynomials \(Q_j(n_1,\ldots,n_m)\)
of degree at most two, \(m\ge1\), and a prime \(p\).
There is an effective construction, independent of \(e\),
of domains
\[
 \mathcal O_K\subseteq A_K\subseteq
 B_K=\mathcal O_K[S,1/F(S)]\subset K(S)
\]
for every number field \(K\) of odd degree prime to \(p\).
Both rings are finitely generated over \(\Z\), have
constant ring \(\mathcal O_K\) and fraction field \(K(S)\).
The second is the normalisation of the first.
For every \(e\) there is a computable bijection
\[
 \{n\in\Z^m:n_1=e+1,\ Q_j(n)=0\ \text{for all }j\}
 \ \longleftrightarrow\
 \{(x,y)\in A_K^2:P_e(x,y)=0\}.
\]
Every pair on the right belongs to \(A_\Q^2\).
The curve is absolutely irreducible of degree three,
with affine normalisation \(\mathbb G_m\).
It has a point in \(B_\Q\) for every \(e\)
and none in \(\mathcal O_K\).
\end{restated}

The result is a bijection for any given quadratic system.
For example, with \(n_2^2=n_1\), an input \(e\ge0\)
gives exactly two points when \(e+1\) is a square and
none otherwise. For undecidability the system is fixed
once and for all. Its coefficients enter the definition
of the ring. The prime \(p=2\) permits every odd degree
of the constant field. Taking \(p=3\) over \(\Q\) gives
the following comparison.

\begin{restated}{th:degree63}
Choose \(p\) odd in Theorem~\ref{th:cusp63}, take \(K=\Q\)
and write \(A=A_\Q\). For every \(G\in\Z[x,y]\) of total
degree at most two,
\[
          G(A^2)\ni0\quad\Longleftrightarrow\quad
          G(\Z^2)\ni0 .
\]
Thus one fixed finitely generated domain of dimension two
with constant ring \(\Z\) has decidable solvability through
degree two and computably enumerable complete solvability
in degree three, for two unknowns and integer coefficients.
\end{restated}

The cusp enters twice. Its tangent condition forces the
parameter to specialise to \(D\), and the first surviving
coefficient is a square. The positions of the monomials
in that square separate all products of two exponents.

\section[Plane cubics over a fixed ring]{Plane cubics over a fixed ring of functions}
\label{sec:cusp63}

The proof uses the polynomial in Definition~\ref{def:cusp63}.
The parameter \(U\) belongs to a larger ring and is recovered
from the two coordinates of a point.

\begin{theorem}\label{th:cusp63}
Fix a list of integral polynomials \(Q_j(n_1,\ldots,n_m)\)
of degree at most two, \(m\ge1\), and a prime \(p\).
There is an effective construction, independent of \(e\),
of domains
\[
 \mathcal O_K\subseteq A_K\subseteq
 B_K=\mathcal O_K[S,1/F(S)]\subset K(S)
\]
for every number field \(K\) of odd degree prime to \(p\).
Both rings are finitely generated over \(\Z\), have
constant ring \(\mathcal O_K\) and fraction field \(K(S)\).
The second is the normalisation of the first.
For every \(e\) there is a computable bijection
\begin{equation}\label{eq:bij63}
 \{n\in\Z^m:n_1=e+1,\ Q_j(n)=0\ \text{for all }j\}
 \ \longleftrightarrow\
 \{(x,y)\in A_K^2:P_e(x,y)=0\}.
\end{equation}
Every pair on the right belongs to \(A_\Q^2\).
The curve is absolutely irreducible of degree three,
with affine normalisation \(\mathbb G_m\).
It has a point in \(B_\Q\) for every \(e\)
and none in \(\mathcal O_K\).
\end{theorem}

\begin{corollary}\label{cor:cusp63}
There exists a single finitely generated domain
\(A\subset\Q(S)\) with \(A\cap\Q=\Z\) for which
solvability of plane cubics with integer coefficients
is computably enumerable complete under many-one reductions.
One may take the same defining data over all number
fields of odd degree, with constants \(\mathcal O_K\).
\end{corollary}

\begin{proof}
Use the representation theorem of Davis, Putnam,
Robinson and Matiyasevich~\cite{DPR,Mat} for a fixed
computably enumerable complete set of nonnegative integers.
Use \(n_1-1\) as its input, replace nonnegative witnesses
by sums of four squares, and introduce a separate
variable for the output of each addition and multiplication.
This gives one list as in Theorem~\ref{th:cusp63}.
Take \(p=2\) for the assertion about all odd degrees.
The equation is effective in \(e\), and the ring can
be enumerated with decidable equality inside \(K(S)\).
The bijection counts witnesses to the specified quadratic
system. It makes no finiteness assumption on their number.
\end{proof}

\subsection{The parameter of the cusp}

For \(U\ne0\) set
\begin{equation}\label{eq:param63}
 X=\frac{(U-D)^2}{U},\qquad Y=\frac{(U-D)^3}{U}.
\end{equation}
On \(X\ne0\) the inverse is \(U=D+Y/X\).
Indeed \(XU=(U-D)^2\), whence
\begin{equation}\label{eq:monic63}
        U^2-(X+2D)U+D^2=0,\qquad D^2/U=X+2D-U.
\end{equation}
These formulas give an isomorphism of the open
subscheme \(X\ne0\) with the multiplicative group
minus \(D\) over every field of characteristic zero. The polynomial
has no factor \(X\), so it is absolutely irreducible.
The monic relation makes the Laurent polynomial ring
in \(U\) finite over the affine coordinate ring.
At \(U=D\) the orders of the two coordinates are two
and three. All the curves become the same curve over
\(\Q\) after replacing \((X,Y)\) by \((X/D,Y/D^2)\).

The prime \(151\) reduces to \(1,5\)
modulo \(3,73\), respectively. Since \(3^{12}\equiv1\bmod73\),
the residues of \(D\) are \(0,2\). At \(U=151\)
the fractions in~\eqref{eq:param63} consequently
reduce to \(31,166\) modulo \(q\), and \(31\) is a unit
there. Thus in any normal domain \(B\) of characteristic
zero with \(q\) a nonunit, every solution in \(B\)
has \(X\ne0\) and determines
\begin{equation}\label{eq:res63}
 U,\ D^2/U\in B,\qquad U\equiv151\pmod{qB}.
\end{equation}
Here integrality follows first from~\eqref{eq:monic63},
then reduction of \(X(U-D)=Y\) gives the congruence.
Conversely a unit \(U\) of \(B\) with that residue gives
a solution in \(B\) by subtracting the shifts and dividing
by \(q\).

\subsection{Quadratic conditions in a truncated polynomial ring}

Write \(H_j(k,n)\) for the homogenisation \(k^2Q_j(n/k)\).
Put \(s_i=3^{i-1}\), and take a power \(d\) of \(p\)
strictly greater than \(2s_m\). There is an effective
rational subspace \(W\subset\Q[T]_{<d}\) such that, for
\[
 L=k+4\sum_{i=1}^m n_iT^{s_i},
 \qquad L^2\in W\quad\Longleftrightarrow\quad
              H_j(k,n)=0\quad\text{for all }j .
\]
In fact the coefficients in degrees \(0,s_i,2s_i\)
and \(s_i+s_l\) for \(i<l\) are \(k^2,8kn_i,16n_i^2\)
and \(32n_i n_l\). These degrees are distinct by
base-three expansion. Take the common kernel of the
linear forms obtained by substituting these coefficient
formulas into the \(H_j\), dividing out the indicated
multipliers.

Use \(T=qS\), and put
\[
       g=151+T^d,\quad J=g-2,\quad
       \epsilon_1=3^{12},\quad \epsilon_i=1\quad(i>1).
\]
Choose distinct powers \(d_i>3d\) of \(p\), and integers
\(r_i\) with \(\epsilon_i+2r_i149^3\equiv1\bmod q\).
Such integers exist since \(149\) is prime to \(2q\).
Define
\begin{equation}\label{eq:factors63}
 f_i=\epsilon_i(1+2T^{s_i}J)+
          2J^3(r_i+T^{d_i-3d}),\qquad F=g\prod_i f_i .
\end{equation}
The polynomial \(g\) is Eisenstein at \(151\) in \(T\).
The reciprocal of \(f_i\) is Eisenstein at two, since
its leading coefficient is odd, all other coefficients
are even and its constant coefficient is two. The
degrees are powers of \(p\), so adjoining any one root to
\(K\) still has the full degree. Indeed its degree over
\(\Q\) divides the product of the relative degree and
\([K:\Q]\). The factors are distinct and remain irreducible.
They are primitive in \(\Z[S]\), as seen from the leading
coefficients \(q^d,2q^{d_i}\) and the constant terms.
Their residues modulo \(q\) are \(151,1,\ldots,1\).

Take \(B_K\) as in the theorem and define
\begin{equation}\label{eq:ring63}
 A_K=\{z\in B_K:z\equiv\gamma+J^2 w(T)\bmod J^3,\
          \gamma\in K,\ w\in W\otimes_\Q K\}.
\end{equation}
The test takes place in \(K[T]/(J^3)\), where the
inverted factors are units. Since \(J^4=0\) there,
this defines a subring containing \(J^3B_K\).
The unique expansion in powers \(1,J,J^2\) with
coefficients of degree less than \(d\) makes the test
effective. Every factor is primitive at every prime
of \(\mathcal O_K\). The minimum coefficient valuation
of a polynomial is additive under multiplication,
by reduction over the residue field after scaling.
In particular the constants of \(B_K\) are exactly
\(\mathcal O_K\), and the same holds for \(A_K\).

\begin{lemma}\label{lem:finite63}
The two rings have the finiteness and normalisation
properties in Theorem~\ref{th:cusp63}. A finite list of
algebra generators for \(A_K\) can be computed.
\end{lemma}

\begin{proof}
There is an isomorphism
\[
 B_K/J^3B_K\simeq R[T]/(J^3),\qquad R=\mathcal O_K[1/(2q)] .
\]
In the quotient on the left, \(J\) is nilpotent and
\(g=2+J\) is a unit, hence two is a unit. Also \(J^3\)
has constant term \(149^3\), coprime to \(q\), and
all other terms in \(S\) are divisible by \(q\).
Thus \(q\) is a unit. Conversely, after the change
\(S=T/q\) all the displayed factors of \(F\) are
invertible on the right since modulo \(J\) they
are \(2,\epsilon_1,\ldots,\epsilon_m\).

The image of \(A_K\) contains \(R\). Monicity in \(T\)
now gives the module generators \(1,T,\ldots,T^{3d-1}\)
for \(B_K\) over \(A_K\), since any remainder in the
common ideal goes into the coefficient of one. That ideal
also gives equality of fraction fields. The polynomial
ring over \(\mathcal O_K\) is normal, as is its localisation
\(B_K\), proving the assertion about normalisation.

For a constructive proof of finite generation, express
products of the module generators and the algebra generators
of \(B_K\) as module combinations by the same division
and lifting procedure. Include the coefficients of these
expressions in a generating list for \(A_K\). Over the
algebra they generate the module span is already a ring
containing the generators of \(B_K\). Thus adjoining
\(J^3\) times the module generators gives the whole
common ideal in the algebra. Finally lift generators of
\(R\) and of the allowed \(J^2\) terms in the quotient.
For the latter clear denominators of the matrix defining
\(W\) and take its integral kernel by Smith reduction.
This basis extends to the kernel over \(R\), which is
torsion free over \(\Z\). Lifts are effective by the two
inverse maps above. The resulting list gives the whole
subring in~\eqref{eq:ring63}.
\end{proof}

\subsection{Recovering both exponents}

\begin{proof}[Proof of Theorem~\ref{th:cusp63}]
Let \(x,y\in A_K\) solve~\eqref{eq:cusp63}.
In \(B_K\), condition~\eqref{eq:res63} and factorisation
in \(K[S]\) give
\[
       U=Cg^k\prod_i f_i^{n_i},\qquad
       k,n_i\in\Z,\qquad C,D^2/C\in\mathcal O_K .
\]
Indeed the factors inverted are precisely the possible
nonconstant prime factors of \(U\), and removing them
leaves constants in \(B_K\) on both sides. Since
\(B_K/qB_K=(\mathcal O_K/q\mathcal O_K)[S]\), we have
\[
        C\,151^k\equiv151\bmod q\mathcal O_K.
\]
In particular \(C\) is a unit at every prime above three.
Its absolute norm is therefore a power of two.
Modulo \(73\), both signs and two are squares, whereas
\(151\equiv5\) is a nonsquare. Taking norms of the
congruence modulo \(73\) gives \(k\) odd, since
\([K:\Q]\) is odd. This argument uses a determinant
modulo \(73\), so ramification causes no exception.

Modulo \(J^2\) the parameter satisfies
\[
  U\equiv u(1+JL/2),\qquad
  u=C2^k3^{12n_1},\qquad
  L=k+4\sum_i n_iT^{s_i}.
\]
Here the factor \(1/2\) comes from \(g=2+J\). This
expansion holds for negative exponents as well.
The vector \(L\) is nonzero modulo \(J\), since
\(k\ne0\) and \(\deg L<d\). Both \(X\) and \(Y\)
have zero first-order coefficient by~\eqref{eq:ring63}.
Using \(Y=X(U-D)\) and comparing first-order terms
gives \(X(u)uL/2=0\bmod J\). Thus \(X(u)=0\), so
\(u=D\). This forces
\[
          C=2^{1-k}3^{12(e+1-n_1)} .
\]
The condition at three gives \(n_1=e+1\), and integrality
of \(C,D^2/C\) gives \(-1\le k\le1\). For \(k=-1\)
the congruence modulo \(73\) would require \(4=5^2\)
in \(\F_{73}\). Hence \(k=1\), \(C=1\).

Now \(U-D\equiv DJL/2\bmod J^2\), so
\begin{equation}\label{eq:read63}
       X\equiv (D/4)J^2L^2,\qquad Y\equiv0\pmod{J^3}.
\end{equation}
Since \(2s_m<d\), the polynomial \(L^2\) needs no
reduction. The test for \(x,y\) on the first coordinate
is precisely \(L^2\in W\), since the constant shifts
are allowed and \(D/(4q)\ne0\) in \(K\). This proves all
the equations \(Q_j(n)=0\).

Conversely a vector on the left of~\eqref{eq:bij63}
gives \(U=g\prod_i f_i^{n_i}\), a unit in \(B_\Q\)
with residue \(151\) modulo \(q\). Formula~\eqref{eq:param63}
therefore gives \(x,y\in B_\Q\), and~\eqref{eq:read63}
puts them in \(A_\Q\). The inverse is recovered by
\(U=D+Y/X\) and the unique exponents of its factors.
This proves the bijection and descent. Already \(U=g\)
gives a solution in \(B_\Q\) for every input. A constant
solution in \(\mathcal O_K\) would have constant \(U\),
contrary to \(k=1\).
\end{proof}

\begin{example}\label{ex:cusp63}
For \(n_2^2=n_1\) use \(m=2\) and the single condition
\([T^6]w=2[T]w\). Indeed these coefficients of \(L^2\)
are \(16n_2^2\) and \(8kn_1\).
The equation has two points for \(e=8\), with parameters
\(gf_1^9 f_2^{\pm3}\), and none for \(e=9\).
\end{example}

\begin{corollary}\label{cor:arity63}
The ring in Corollary~\ref{cor:cusp63} admits undecidable
families of equations with integer coefficients in exactly
three and exactly four unknowns. One can take cubics with
free coordinates, or quartics for which projection onto
the first two coordinates is bijective on ring solutions.
\end{corollary}
\begin{proof}
For cubics replace \(x\) by \(x+z\) or \(x+z+t\).
These invertible linear changes preserve absolute
irreducibility and the extra coordinates are free.
For the stronger assertion about the fibres take respectively
\begin{align*}
   (z-X^2)^2+(Y^2-zY-DzX)^2&=0,\\
   (z-X^2)^2+(t-XY)^2+(Y^2-Xt-DzX)^2&=0.
\end{align*}
Every odd-degree number field has a real embedding and
\(K(S)\) is orderable, so every square must vanish.
In both cases \(z=X^2\), and in the second \(t=XY\).
The remaining equation is exactly~\eqref{eq:cusp63}.
\end{proof}
\section[The least degree in two variables]{The least degree in two variables over the constructed ring}
\label{sec:degree63}

The same condition that permits the cusp to record products
rules out nonconstant solutions on affine conics with two
points at infinity. Conics with just one point at infinity
require a different argument.

\begin{theorem}\label{th:degree63}
Choose \(p\) odd in Theorem~\ref{th:cusp63}, take \(K=\Q\)
and write \(A=A_\Q\). For every \(G\in\Z[x,y]\) of total
degree at most two,
\[
          G(A^2)\ni0\quad\Longleftrightarrow\quad
          G(\Z^2)\ni0 .
\]
Thus one fixed finitely generated domain of dimension two
with constant ring \(\Z\) has decidable solvability through
degree two and computably enumerable complete solvability
in degree three, for two unknowns and integer coefficients.
\end{theorem}

\begin{lemma}\label{lem:parabola63}
Let \(B=\Z[S,1/F]\) with \(F\) a primitive nonzero
polynomial in \(\Z[S]\). Suppose \(u\in B\) satisfies
\(h_j(u)\in MB\) for a finite list \(h_j\in\Z[Z]\)
and a positive integer \(M\). Then there is an integer
\(a\) with \(M\mid h_j(a)\) for every \(j\).
\end{lemma}

\begin{proof}
Treat a prime power \(\ell^b\) dividing \(M\) by induction
on \(b\), with the case \(b=0\) immediate. If every
coefficient is divisible by \(\ell\), divide the list
and modulus by \(\ell\). Otherwise the image of \(u\)
in \(B/\ell B\subset\F_\ell(S)\) is algebraic over
\(\F_\ell\), hence belongs to \(\F_\ell\). Lift this
residue to \(a_0\in\Z\). Then \(u=a_0+\ell v\)
for \(v\in B\), and every \(h_j(a_0+\ell Z)/\ell\)
has integral coefficients since \(\ell\mid h_j(a_0)\).
Induction applied to \(v\) and this list gives an
integer in place of \(v\). Combine the answers by the
Chinese remainder theorem.
\end{proof}

\begin{lemma}\label{lem:torus63}
For \(A\) as in Theorem~\ref{th:degree63} and any
extension \(E/\Q\) of degree at most two, every unit
of \(E\otimes_\Z A\) belongs to \(E^\times\).
\end{lemma}

\begin{proof}
Embed this algebra into \(E[S,1/F]\) by flatness.
The degrees in~\eqref{eq:factors63} are powers of
an odd prime, so the factors stay irreducible over \(E\).
Thus a unit has the form \(Cg^k\prod_i f_i^{n_i}\) with
\(C\in E^\times\). Its first-order term in \(J\) vanishes
by~\eqref{eq:ring63}, also after scalar extension.
The expansion in the proof of Theorem~\ref{th:cusp63}
then gives
\[
         k+4\sum_i n_i T^{s_i}=0\bmod J .
\]
The degree bound forces \(k=n_1=\cdots=n_m=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:degree63}]
Only the forward implication needs proof. For a line,
divisibility of the constant term by the gcd of the
two linear coefficients follows from \(A\cap\Q=\Z\).
This also treats a union of rational lines. For two
conjugate lines defined over a quadratic field a solution
in \(\Q(S)\) lies on both by conjugation. The lines
are either disjoint or meet at a rational point.
A repeated line is rational. Constant polynomials are
immediate.

For a geometrically integral conic suppose first that
the quadratic part has rank two. Translate the centre
to the origin over \(\Q\) and split the binary form over
a field \(E\) of degree at most two. Its equation becomes
\(uv=b\) for \(b\in E^\times\) and independent affine
linear forms \(u,v\). On a point in \(A^2\) both are
units after extending scalars. Lemma~\ref{lem:torus63}
makes both constant. The original coordinates therefore
belong to \(A\cap\Q=\Z\).

If the quadratic part has rank one, a rational invertible
linear change puts it in the form \(a t^2\), with
\(a\ne0\). The coefficient of the other variable is
nonzero by geometric integrality. Thus both original
coordinates are polynomials of degree at most two in
\(t\). Scale \(t\) so that it is an integral linear form
in \(x,y\), and write the inverse parametrisation as
\((h_1(t)/M,h_2(t)/M)\) with integral polynomials.
A point in \(A^2\) supplies the congruences of
Lemma~\ref{lem:parabola63} in \(B_\Q\). An ordinary
integer parameter obtained there gives an integer point.

For completeness, the ordinary decision in the rank-one
case just tests the finitely many residues modulo \(M\).
In the rank-two case rational splitting reduces to
factoring an integer after clearing denominators, with
the inverse change imposing congruences. For a quadratic
splitting field write the form as a rational multiple
of a norm and clear denominators. The parameter
\(\alpha\in\mathcal O_E\) must have a given nonzero
integer norm and satisfy the inverse affine change, a
finite list of residue conditions on an integral basis.
For an imaginary field the norm bounds both coordinates.
For a real field find a totally positive unit \(\eta>1\)
of norm one by enumeration, which terminates by Pell's
theorem. Multiplication by a computable power \(\eta^b\)
is the identity modulo the common modulus. Every orbit
then meets \(1\le|\alpha|<\eta^b\) in the first embedding,
and the norm bounds the other embedding there. A finite
lattice search suffices.

Apply Corollary~\ref{cor:cusp63} with the list used in
its proof and \(p=3\). The dimension is two by finiteness
of the normalisation over \(A\) and the dimension of
\(\Z[S,1/F]\).
\end{proof}

This distinction concerns the degree in two unknowns over
one specified ring. It leaves the decision problem over
ordinary integers in three or four unknowns open.

\section[Changing the ring]{Changing the ring while keeping two variables}
\label{sec:change63}

\begin{proposition}\label{prop:periodshort63}
Let \(D_0\) be a characteristic-zero domain containing
\(c\bar D_0\) for a positive integer \(c\), where
\(\bar D_0\) is its normalisation. Solubility of
\eqref{eq:cusp63} over \(D_0\) depends only on
\(a_e=3^{12(e+1)}\bmod219c\). The set of accepted
indices is eventually periodic and is either empty or
full if \(D_0\) is normal. Every subring of a number
field satisfies the hypothesis for some \(c\).
\end{proposition}

\begin{proof}
Write \(D\) for \(D_0\) in this proof, so the parameter
in the equation is written \(2a_e\).
If \(219\) is a unit take \(X=Y=0\). Otherwise \(X\ne0\)
since \(31\) is prime to \(219\). At a solution put
\(U=2a_e+Y/X\). Then \(XU=(U-2a_e)^2\), giving
\(U,4a_e^2/U\in\bar D\) by the monic equation for \(U\).
Reducing \(X(U-2a_e)=Y\) modulo \(219\) gives
\(U\equiv151\), since \(a_e\equiv0,1\) modulo \(3,73\),
respectively. Hence \(U\) and \(3\) generate the unit
ideal, so \(4/U\in\bar D\). The coordinates now read
\[
   X=U-4a_e+(4/U)a_e^2,\qquad
   Y=U^2-6Ua_e+12a_e^2-2(4/U)a_e^3 .
\]
Keeping \(U\) fixed preserves membership of \(x,y\) in
\(D\) whenever \(a_e\) is unchanged modulo \(219c\).
Powers in a finite ring are eventually periodic.
For \(c=1\) their residues here are constant.

For a subring \(D\) of a number field let
\(k=\operatorname{Frac}D\). The rational span of \(D\)
is the field \(k\), so an integer \(c>0\) clears a basis
of \(\mathcal O_k\) into \(D\). Then
\(c\mathcal O_k[D]\subseteq D\). The ring \(\mathcal O_k[D]\)
is the union of the rings of integers of \(k\) localised
at the poles of finite lists from \(D\). Indeed the
fractional ideal generated by \(1\) and such a list has
negative orders exactly at those poles, and the union
of its powers gives this localisation. The directed union
is normal and integral over \(D\), hence equals \(\bar D\).

This proves the assertion. It gives no uniform procedure
for computing the accepted classes from an arbitrary
description of a subring.
\end{proof}

\subsection{A quadratic equation with infinitely many denominators}

We next keep the constant ring and change the allowed poles.
The question is whether a unit can reduce to two modulo
an integer. The degree of a product of linear factors after
reduction detects the allowed primes.

\begin{theorem}\label{th:punctures63}
Let \(\mathcal P\) be any computably enumerable set of
primes greater than three. There is a recursive set of
nonzero rational points, the same for every number field
\(K\), giving a localisation \(R_K\) of \(\mathcal O_K[T]\)
at the corresponding primitive linear polynomials.
It is a Noetherian regular domain with fraction field
\(K(T)\) and constant ring \(\mathcal O_K\).
Membership in \(R_K\) is decidable uniformly in \(K\).
For each integer \(m\ge1\), the equation
\begin{equation}\label{eq:punctures63}
                     (2+mx)y=1
\end{equation}
has a solution in \(R_K\) precisely when at least one of
the following conditions holds.
\begin{enumerate}
\item Every prime divisor of \(m\) belongs to
\(\mathcal P\cup\{3\}\).
\item Some \(\gamma\in\mathcal O_K^\times\) satisfies
\(\gamma\equiv2\bmod m\mathcal O_K\).
\end{enumerate}
The second condition implies \(m\mid 2^{[K:\Q]}\pm1\)
for one choice of sign. Over \(\Q\) it contributes no
additional inputs. Every nonempty solution set is infinite.
\end{theorem}

\begin{proof}
Effectively list all positive integers supported on
\(\mathcal P\), including \(1\), as a sequence \(a_k\),
\(k\ge1\), with each value occurring infinitely often.
For example at step \(j\) append the integers up to \(j\)
supported on the primes seen in the first \(j\) steps
of the enumeration. Set
\[
    b_k=3^k a_k,\qquad f_k=2+b_kT,\qquad
    R_K=\mathcal O_K[T,1/f_k:k\ge1].
\]
The removed rational points are \(-2/b_k\). Their number
up to multiplicative height \(H\) is at most \(\log_3 H\)
for \(H\ge1\). The exponent of three in \(b_k\) recovers
\(k\), so membership of a rational point in the list
is decidable.

Regularity and the Noetherian property follow by localisation.
Each \(f_k\) has minimum coefficient valuation zero at every
finite place of \(K\), since \(b_k\) is odd. The product rule
for these valuations shows \(R_K\cap K=\mathcal O_K\).
For a reduced rational function in \(K(T)\), factor its
denominator over \(K\) and check that all factors are
linear with zeros on the list. Multiply by the corresponding
powers of the \(f_k\). The resulting polynomial must have
coefficients in \(\mathcal O_K\), since no product of further
\(f_k\)'s can remove a negative minimum valuation. These
tests are also sufficient. Factorisation over \(K[T]\)
and the constant-ring assertion give
\[
       R_K^\times=
       \left\{\gamma\prod_k f_k^{n_k}:
          \gamma\in\mathcal O_K^\times,\quad n_k\in\Z,\
          n_k=0\text{ for almost all }k\right\}.
\]

If \(m=3^a b\) satisfies the first condition, with
\(3\nmid b\), choose \(k\ge a\) with \(a_k=b\).
Then \(x=(b_k/m)T,\ y=1/f_k\) work. A constant unit in
the second condition gives \(x=(\gamma-2)/m,\ y=1/\gamma\).
Conversely a solution supplies a unit
\[
                  u=2+mx=\gamma\prod_k f_k^{n_k}.
\]
An even \(m\) is impossible since \(2\) is a nonunit.
If the first condition fails, take a prime \(p\mid m\)
outside \(\mathcal P\cup\{3\}\) and any prime ideal of
\(\mathcal O_K\) above it. After reducing in the rational
function field of its residue field, each \(f_k\) still has
degree one. The product is the nonzero constant \(2\).
Comparing degrees of numerator and denominator gives
\(\sum_k n_k=0\), even if many roots coincide in reduction.
Now evaluate at \(T=0\) in the original ring. This map
has values in \(\mathcal O_K[1/2]\) and sends \(u\) to
\(\gamma\). Thus \(\gamma-2\) belongs to
\(m\mathcal O_K[1/2]\cap\mathcal O_K=m\mathcal O_K\)
since \(m\) is odd. This proves the full congruence at
all primes over \(m\), with multiplicities. It does not
require the constant unit to be rational. Taking the
determinant of multiplication on the integral lattice gives
\[
                2^{[K:\Q]}\equiv N_{K/\Q}(\gamma)=\pm1\bmod m .
\]
For \(K=\Q\) this only allows \(m=1,3\).
The second condition can be tested in the finite residue
ring using generators of the ordinary unit group~\cite{CohenStevenhagen}.

Finally, two distinct \(b_i,b_j\) coincide modulo \(m\).
The nonconstant unit \(f_i/f_j\) is then one modulo \(m\).
Multiplying any successful unit by its successive powers gives
infinitely many different solutions.
\end{proof}

\begin{example}
For an enumeration with \(13,37\in\mathcal P\), one may
prefix the sequence by eleven entries, all one except
\(a_3=13\cdot37=481\). The input \(m=4329=9\cdot481\)
has the solution \(x=3T,\ y=1/(2+12987T)\).
For a collision note that \(3^5\equiv-1\bmod61\), so \(f_1/f_{11}\) reduces
to one modulo \(61\). Such collisions preserve the
degree argument.

The constant-unit alternative can add inputs in even degree.
Take \(K=\Q(\sqrt5)\) and \(\omega^2+3\omega+1=0\).
Then \((2+5\omega)(13+5\omega)=1\). Even for
\(5\notin\mathcal P\), the input \(m=5\) accepts
\(x=\omega,\ y=13+5\omega\).
\end{example}

\begin{corollary}\label{cor:punctures63}
One recursive list of rational points makes the problem
for the fixed family \eqref{eq:punctures63} computably
enumerable complete over every \(R_K\). The same prime
inputs work simultaneously over all odd-degree fields.
For integer coefficients, two is the least number of
unknowns and two the least total degree for undecidability
of a single equation on each of these rings.
\end{corollary}

\begin{proof}
Let \(p_i\), \(i\ge0\), enumerate the primes \(13\bmod24\)
in increasing order, using Dirichlet's theorem. Take
\(\mathcal P=\{p_i:i\in W\}\) for a computably enumerable
complete set \(W\), with infinitely many copies of each
input by a computable pairing. At \(m=p_i\) the second
condition of the theorem fails in every odd degree.
Indeed \(2\) is a nonsquare modulo \(p_i\) and both signs
are squares. For arbitrary degree \(h\) it suffices to use
a copy with \(p_i>2^h+1\). The equation is smooth and
geometrically integral over \(\Q\) by the change of variable
\(u=2+mx\). Computable enumerability follows from the
membership algorithm.

A root in \(K(T)\) of a nonzero univariate integer polynomial
belongs to \(K\), so factorisation and integrality decide
the one-variable problem. For an integer linear equation,
the gcd of the coefficients of its unknowns must divide
the constant term in \(R_K\), hence in \(\Z\) since
\(R_K\cap\Q=\Z\). This suffices by B\'ezout, with constant
equations checked separately. The rings are not of finite
type over \(\Z\), since a finite list of generators can have
poles at only finitely many of the distinct points.
\end{proof}

\begin{remark}
The deleted points can be made arbitrarily sparse in
a prescribed effective sense. For any computable strictly
increasing sequence of positive integers \(h(k)\), replace
\(3^k\) by \(3^{h(k)}\). To recover the index, search
until \(h(k)\) reaches or exceeds the given valuation.
The proof is unchanged. At most
\(\#\{k:h(k)\le\log_3 H\}\) points have height at most \(H\).
\end{remark}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}